\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[title]{appendix}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={Three-point and k-point kissing bounds match the linear programming exponent at subexponential levels (conditional)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{auxlemma}{Lemma}[section]
\newcommand{\R}{\mathbb R}
\newcommand{\emp}{\varnothing}
\newcommand{\dd}{\,d}
\title{Three-point and k-point kissing bounds match the linear programming exponent at subexponential levels (conditional)}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 29, 2026}
\begin{document}
\maketitle
\begin{abstract}
After optimizing the degree in each dimension $n$, the Bachoc--Vallentin three-point bound for kissing numbers grows as $e^{(0.2749027991\ldots+o(1))n}$, matching the Delsarte linear programming bound.
The same rate holds for the $k$-point bounds of de Laat, Machado, de Oliveira Filho and Vallentin and of Bekker and de Oliveira Filho whenever $\log k=o(n)$.
These conclusions assume the spherical rate theorem and estimates in a preprint by Andrew Salmon.
We extend Salmon's concentration argument to Gegenbauer coefficients of either sign and use Hahn--Banach separation to obtain a nearly uniform density on the allowed inner products whose kernel has exponentially small eigenvalues on nonconstant harmonics.
Multiplying this density over pairs, as in the Euclidean packing argument of janahesse580, gives feasible measures.
Lean checks the proof for ordered-tuple versions of the programs, assuming Salmon's inputs, standard spherical identities and the Bachoc--Vallentin block factorization; their identification with the published formulations is by hand.

This work has not yet been reviewed by experts. The proofs, Lean formalization and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}
The kissing number $\tau_n$ is the largest number of unit balls with disjoint interiors that can touch a central unit ball in $\R^n$ without overlapping it.
Equivalently, $\tau_n$ is the largest size of a subset of $X=S^{n-1}$ with inner products at most $1/2$ between distinct points \cite[\S1, p.~2]{BV}.
Throughout, fix $0<s<1$. An $s$-code is a finite subset of $X$ with $x\cdot y\le s$ for distinct points.

The Delsarte bound for polynomials is due to Delsarte, Goethals and Seidel \cite[Theorem~4.3]{DGS}.
In the series formulation, $\mathcal D_n(s)$ is the infimum of $g(1)$ over
$g=1+\sum_{j\ge1}c_jP_j$ with nonnegative summable coefficients and $g\le0$ on $[-1,s]$ \cite[Definitions 2.1 and 2.3]{S}, where $P_j$ is the degree $j$ Gegenbauer polynomial for $X$ with $P_j(1)=1$.
Every $s$-code has at most $\mathcal D_n(s)$ points, so $\mathcal D_n(s)$ is an upper bound on code size.
Salmon \cite[Theorem~1.1, (1.2) and Remark~1.4]{S} gives the rate
$F_S(s)=\lim_{n\to\infty} n^{-1}\log\mathcal D_n(s)$, with $F_S(1/2)=0.2749027991\ldots$ in natural logarithms.

Bachoc and Vallentin \cite[\S\S3--5]{BV} improved some finite-dimensional upper bounds on code size by testing triples.
De Laat et al.\ \cite[\S2]{dL} extended the tests to sets of at most $k$ points (level $k$), and Bekker and de Oliveira Filho \cite[\S3 and Theorem~4.2]{BO} included the empty set and obtained the exact maximum code size $\alpha$ for $k\ge\alpha+2$.
Each of the five resulting program values (the Bachoc--Vallentin three-point primal $\mathrm{BV}_d$ and dual $\mathrm{BV}_d^*$ at degree $d$, the de Laat et al.\ level-$k$ primal $\Lambda_k$ and dual $\Lambda_k^*$, and the Bekker--de Oliveira Filho level-$k$ value $\Delta_k$) gives an upper bound on the size of every $s$-code.
For Euclidean packing density, Zubrilina \cite[Theorem~1]{Z} improves on the Cohn--Elkies exponent determined in \cite[Chapter~1, Theorem~1.1]{O}, and janahesse580 \cite[Theorems~1.1--1.2]{H} proves exponential lower bounds for the $k$-point relaxation of Cohn, de Laat and Salmon and the positive-measure Lasserre relaxation of Cohn and Salmon.

Can the spherical programs improve the Delsarte exponent at subexponential levels?
Our answer is conditional because the analytic inputs come from Salmon's unrefereed preprint \cite{S}; Appendix~\ref{sec:programs} collects the five program formulations (using a star for dual infima).

\begin{theorem}\label{thm:main}
Fix $0<s<1$. Assume Salmon's spherical rate theorem
$\lim_{n\to\infty} n^{-1}\log\mathcal D_n(u)=F_S(u)$ for the Delsarte bound, continuity of $F_S$ and the vertical integral and slope estimates \eqref{eq:salmon} for every $0<u<1$ \cite[Theorem~1.1, Lemma~3.9 and Theorem~4.8]{S}.
Use the standard spherical measure and harmonic identities and the Bachoc--Vallentin Gram factorization listed in Section~\ref{sec:check}.
For codes on $S^{n-1}$ with inner products at most $s$ between distinct points, let $U_n$ be any of
\begin{itemize}
\item the Bekker--de Oliveira Filho level-$k$ supremum $\Delta_k$,
\item the de Laat--Machado--de Oliveira Filho--Vallentin level-$k$ primal supremum $\Lambda_k$ or dual infimum $\Lambda_k^*$,
\item the Bachoc--Vallentin three-point primal or dual value optimized over degree, $\inf_{d\ge0}\mathrm{BV}_d$ or $\inf_{d\ge0}\mathrm{BV}_d^*$, respectively, with $\cos\theta=s$ and each infimum over finite integer degrees at that dimension.
\end{itemize}
In the level-$k$ programs, for each fixed code of at most $k-2$ points, the kernel is symmetric and positive semidefinite on the whole sphere (with an additional empty choice for $\Delta_k$), even at points that cannot join the code. Continuity is joint in the fixed code and both arguments.

For every $0<r<F_S(s)$ there is a $c=c(r,s)>0$ such that for all sufficiently large $n$ and all integers $2\le k\le e^{cn}$,
\[
 e^{nr}\le U_n.
\]
The lower bound also holds for $\mathrm{BV}_d$ and $\mathrm{BV}_d^*$ at every degree $d$, allowing infinite values.
For every sequence $k=k(n)\ge2$ with $\log k=o(n)$,
\[
 \lim_{n\to\infty} n^{-1}\log U_n=F_S(s).
\]
\end{theorem}

The proof gives the comparison $e^{nr}\le U_n\le\mathcal D_n(s)$ in the same range. Only the lower estimate applies degree by degree.
At $s=1/2$ this comparison determines the rates of the bounds without determining the growth rate of $\tau_n$ itself.

\paragraph{Proof overview.}
Lemma~\ref{lem:tail} extends Salmon's concentration estimate to signed Gegenbauer sums, enabling Hahn--Banach separation in Lemma~\ref{lem:density} to produce the new ingredient: a spherical pair density $b\le 1+O(e^{-\delta n})$ whose nonconstant eigenvalues have magnitude at most $e^{-nR}/(1-e^{-nR})$ for a rate $R>r$.
Section~\ref{sec:products} multiplies $b$ over pairs to build feasible level-$k$ measures, where the spectral estimate controls the compounding pointwise factors after completing a square; Appendix~\ref{sec:deferred} transfers this measure to triples, and Section~\ref{sec:triples} uses Delsarte polynomials for all five upper bounds.
Kuna, Lebowitz and Speer \cite[(3.1)]{KLS} trace the product construction for point processes to Ambartzumian and Sukiasian \cite{AS}.
Section~\ref{sec:products} follows the anchor argument of janahesse580 \cite[\S2, (2.3), Proposition~4.1 and (4.1)]{H} for the product measure \eqref{eq:prod}, the decomposition \eqref{eq:block} with its factorial cancellations and factor bound, and the finite-net approximation in Appendix~\ref{sec:continuous}.

\section{From concentration to a pair density}\label{sec:input}
Let $\mu$ be uniform probability on $X$ and $\nu$ the law of $x\cdot y$ under $\mu^2$, with density $\omega_n(t)$ proportional to $(1-t^2)^{(n-3)/2}$ on $[-1,1]$.
Take $n\ge3$ and $P_0=1$.

\paragraph{Inputs from Salmon.}
The upper bound in Salmon's rate theorem uses the moving-subspace construction of OpenAI \cite[Chapter~2]{O} via \cite[\S5, Theorem~5.4]{S}.
For the lower bound we need two estimates on Laplace transforms.
For $z\in\mathbb C$ set
\[
 I_j(z)=\int e^{nzt}P_j(t)\dd\nu(t),\qquad
 \Xi_n(z)=\frac1n\log\sup_{j\ge0}|I_j(z)|,
 \qquad \Theta=(\limsup_n\Xi_n)^* ,
\]
where the star denotes upper semicontinuous regularization.
By \cite[Proposition~2.7 and \S2]{S}, $\Xi_n$ is finite and continuous.
Let $V_{n,R}$ be the regularized supremum of all subharmonic functions on $\mathbb C$ bounded above by the obstacle
$\min\{|\operatorname{Re}z|,R+\Xi_n(z)\}$, and define $V_R$ by replacing $\Xi_n$ with $\Theta$.
For $\sigma>0$ put
\[
 \psi_{n,R}(\sigma)=\frac1{2n}\log\left(\frac n\pi
 \int_{\R}e^{2nV_{n,R}(\sigma+i\eta)}\dd\eta\right),
 \qquad m_R(\sigma)=\sup_{\eta\in\R} V_R(\sigma+i\eta).
\]
For fixed $0<u<1$ and $R=F_S(u)$ we assume
\begin{equation}\label{eq:salmon}
 \limsup_n \psi_{n,R}(\sigma)\le m_R(\sigma)\quad(\sigma>0),
 \qquad \inf_{\sigma>0}m_R(\sigma)/\sigma=u .
\end{equation}
The first estimate \cite[Lemma~3.9]{S} controls growth along a vertical line, and the second \cite[Theorem~4.8]{S} gives the best slope $u<s$ from the origin for $m_R$.

By the code bound \cite[Theorem~4.3]{DGS} and its series extension, $F_S(s)>0$: a maximal $s$-code covers $X$ by caps of measure $\nu((s,1])$, exponentially small by the formula for $\omega_n$ and its $O(\sqrt n)$ normalizing factor.
Fix $0<r<F_S(s)$ and choose $0<u<s$ with $R=F_S(u)>r$ by continuity.
We use absolute coefficient mass as in Salmon's work on designs \cite[Definition~9.1]{D}, here normalizing by the integral of $|g|$.

\begin{lemma}\label{lem:tail}
Fix $0<u<s<1$ and $R=F_S(u)$. Assume \eqref{eq:salmon} at $u$.
For each finite $I\subseteq\{0,1,\ldots\}$ and real coefficients $c_j$, put $g=\sum_{j\in I}c_jP_j$, $A=\sum_{j\in I}|c_j|$ and $M=\int|g|\dd\nu$.
For some $\gamma>0$ and all sufficiently large $n$, every such sum satisfies
\[
 A\le e^{nR}M\quad\Longrightarrow\quad
                 \int_{t>s}|g|\dd\nu\le e^{-\gamma n}M .
\]
\end{lemma}
\begin{proof}
Suppose $M>0$ and the hypothesis holds. The case $M=0$ is immediate.
In place of the nonnegative coefficient step of Salmon's Lemma 2.10, use
\[
 \widehat g(z)=\int e^{nzt}g(t)\dd\nu(t),
 \qquad |\widehat g(z)|
 \le\min\{M e^{n|\operatorname{Re}z|},A e^{n\Xi_n(z)}\}.
\]
The first bound is Salmon's Lemma~2.6, valid for signed $g$. The second follows by the triangle inequality applied to the sum over $j$.
The entire transform cannot vanish identically, since its derivatives at zero would give vanishing moments against all polynomials, including $g$.
Thus $n^{-1}\log(|\widehat g|/M)$ is subharmonic, with value $-\infty$ at zeros. The displayed bounds put it below the finite obstacle and hence below $V_{n,R}$.

We tilt the signed density by multiplying by $e^{n\sigma t}$ as in \cite[Lemma~3.1]{S}.
Extend $p(t)=e^{n\sigma t}g(t)\omega_n(t)$ by zero outside $[-1,1]$.
It is bounded with compact support. Its Fourier transform at angular frequency $-n\eta$ is $\widehat g(\sigma+i\eta)$, so Plancherel gives
\[
 \|p\|_2^2=\frac n{2\pi}\int_{\R}|\widehat g(\sigma+i\eta)|^2\dd\eta
 \le \tfrac12 M^2 e^{2n\psi_{n,R}(\sigma)} .
\]
By Cauchy--Schwarz the desired tail is at most
$e^{-n\sigma s}\sqrt2\|p\|_2$.
By \eqref{eq:salmon} choose $\sigma$ with $\sigma s-m_R(\sigma)>2\gamma>0$.
Eventually $\psi_{n,R}(\sigma)\le m_R(\sigma)+\gamma$.
The choices of $\sigma$ and $\gamma$ are independent of $g$ and its degree.
\end{proof}

\begin{lemma}\label{lem:density}
Assume the conclusion of Lemma~\ref{lem:tail} for $s$, $R>0$ and $\gamma>0$. Set $h=e^{-nR}$, $\varepsilon=2e^{-\gamma n}$, $C=(1+\varepsilon)/(1-h)$ and $\rho=h/(1-h)$.
For all sufficiently large $n$ there is a Borel function $b:\R\to[0,C]$ with
$b(t)=0$ for $t>s$, $\int b\dd\nu=1$ and $|\int bP_j\dd\nu|\le\rho$ for every $j\ge1$.
The operator $T$ on $L^2(\mu)$ with kernel $B(x,y)=b(x\cdot y)$ satisfies
$\|T-J\|\le\rho$, where $J$ projects onto constants.
\end{lemma}
\begin{proof}
Take $n$ large enough for Lemma~\ref{lem:tail} and $\varepsilon\le1$. Since $R>0$, we have $h<1$.
Consider the convex subset of $L^\infty(\nu)$ of functions $b_0$ vanishing above $s$ and lying in $[1-\varepsilon,1+\varepsilon]$ elsewhere, almost everywhere.
Testing against nonnegative integrable functions on each region shows this set is weak-star closed, and it is bounded by $1+\varepsilon$, hence weak-star compact by Banach--Alaoglu.
Write $G$ and $D$ for the integrals of $|g|$ on $t\le s$ and $t>s$, respectively.
Choosing the endpoint according to the sign of $g$ gives
\begin{equation}\label{eq:sup}
 \max_{b_0}\int(b_0-1)g\dd\nu
     =\varepsilon G-\int_{t>s} g\dd\nu\ \ge -hA .
\end{equation}
If $hA\le M$, then $2D\le\varepsilon(G+D)$ by Lemma~\ref{lem:tail}, so
$D\le(2-\varepsilon)D\le\varepsilon G$.
Otherwise the expression is at least $-M>-hA$.

For any finite index set, the compact convex image under the moments
$\int (b_0-1)P_j\dd\nu$ intersects the cube of radius $h$ in the maximum norm;
otherwise strict Hahn--Banach separation gives coefficients $c_j$ for which the maximum in \eqref{eq:sup} falls below the minimum on the cube, namely $-hA$.
Each moment constraint is weak-star closed, so compactness yields one $b_0$ satisfying them all.
The zeroth gives $\int b_0\dd\nu\in[1-h,1+h]$; choose a Borel representative respecting the restrictions everywhere and divide by its integral to obtain $b$.

On harmonics of degree $j$ the eigenvalue of $T$ is $\int bP_j\dd\nu$.
The addition formula \cite[(2.1)]{S} gives this for polynomials; approximating $b$ by polynomials in $L^2(\nu)$ gives Hilbert--Schmidt (hence operator-norm) convergence of the kernels since $x\cdot y$ has law $\nu$, and moment convergence by Cauchy--Schwarz.
The eigenvalue is one on constants and at most $\rho$ in absolute value in every positive degree, so completeness of the spherical harmonics yields the assertion.
\end{proof}

\section{Products over pairs}\label{sec:products}
Join distinct points of $X$ when $x\cdot y>s$. This is a topological packing graph \cite[\S2]{dL}, since every finite clique extends to an open clique by continuity.
Write $I_m$ for independent subsets of size at most $m$, and $I_{=m}$ for the stratum of size $m$.
Each stratum is a compact quotient of the allowed ordered tuples by permutations, open and closed in $I_m$ by the minimum distance $\sqrt{2-2s}$ between distinct code points.

Put $L=e^{nr}$.
On $I_{=m}$, $0\le m\le k$, define $\lambda$ by pushing forward to unordered sets the measures
\begin{equation}\label{eq:prod}
             \frac{L^m}{m!}\prod_{i<j} B(x_i,x_j)\dd\mu^m .
\end{equation}
The densities vanish on collisions and forbidden pairs.
These are finite Radon measures, with masses $1,L,L^2/2$ on the first three strata.

\paragraph{Positivity at a fixed anchor.}
For $\Delta_k$ of Bekker and de Oliveira Filho the empty mass must equal one and the objective is the singleton mass.
The constraint $B_k^*\lambda\in M(I_1^2\times I_{k-2})_{\succeq 0}$, with $B_k$ as in \cite[(1)]{BO}, requires
\begin{equation}\label{eq:test}
 \int_{I_k}\ \sum_{Q\cup U\cup V=S} W(Q,U,V)\dd\lambda(S)\ \ge0 ,
\end{equation}
where $Q\in I_{k-2}$ is the anchor and $U,V\in I_1$ are the slots.
Each slot may be empty or hold one point. Overlaps with the anchor and between slots are allowed.
For $\Delta_k$, the test runs over all jointly continuous real kernels on $I_{k-2}\times I_1^2$ that are symmetric and positive semidefinite in the two slots at each anchor \cite[\S3]{BO}.
For $\Lambda_k$ and $\Lambda_k^*$ the slot space is $X$ instead of $I_1$ \cite[\S2]{dL}.

Call a slot compatible with $Q$ if its union with $Q$ is independent.
In three auxiliary programs require continuity only on triples $(Q,U,V)$ with both slots individually compatible, and symmetry and positive semidefiniteness only on that slot space for each $Q$.
Keep the objectives, normalizations and union sums of Appendix~\ref{sec:programs}.

\begin{lemma}\label{lem:restriction}
Let $k\ge2$. Every measure feasible for either auxiliary primal is feasible for the corresponding published primal, $\Delta_k$ or $\Lambda_k$.
Every witness for $\Lambda_k^*$ restricts to an auxiliary dual witness of the same cost.
\end{lemma}

Lemma~\ref{lem:restriction} is proved in Appendix~\ref{sec:deferred}.
Hence each auxiliary value is at most its published counterpart (for primal suprema assuming auxiliary feasibility and a published objective bounded above; for the dual infimum assuming published feasibility and an auxiliary objective bounded below), so we use compatible slots for lower bounds and all slots for upper bounds.

Group the terms by $Q$. First consider $W(Q,U,V)=f(U)f(V)$ at that anchor.
Write $f(x)=f(\{x\})$, $a=f(\emp)+\sum_{u\in Q}f(u)$ and $w(x)=\prod_{u\in Q}B(u,x)$.
The integrand against $\lambda(dQ)$ becomes
\begin{align}
 &a^2+2aL\int wf\dd\mu+L\int wf^2\dd\mu+L^2\langle wf,T(wf)\rangle \nonumber\\
 &\quad=\left(a+L\int wf\dd\mu\right)^2+L\int wf^2\dd\mu
             +L^2\langle wf,(T-J)(wf)\rangle . \label{eq:block}
\end{align}
The four terms count no new point, a new point in one slot, a repeated new point and two distinct ordered new points.
For $q=|Q|$ the choices of a new point or an ordered pair cancel the extra factors $q+1$ or $(q+2)(q+1)$ in \eqref{eq:prod}.
The remaining factors are $w$ for each new point and $B$ between two distinct new points.

Here $L\rho C^q\le1$ plays the role of the hypothesis in \cite[Proposition~4.1]{H}.
The last two terms in \eqref{eq:block} sum to at least
$L(1-L\rho C^q)\int wf^2\dd\mu$ by Lemma~\ref{lem:density} and $w^2\le C^qw$.
For $c=\min(\gamma,R)/2$ and $q\le e^{cn}$,
$q\log C\le q(\varepsilon+2h)=o(1)$ uniformly once $h\le1/2$.
Also $L\rho\to0$ since $r<R$. This proves positivity even for bounded Borel $f$.

The finite-net argument of \cite[\S2]{H} in Appendix~\ref{sec:continuous} extends this calculation to continuous positive semidefinite kernels and justifies integration over $Q$.

\paragraph{Nonempty sets and level-$k$ lower bounds.}
For $\Lambda_k$ of de Laat et al.\ \cite[(3)]{dL}, the test is \eqref{eq:test} on nonempty sets with both slots restricted to singletons; the singleton mass must be one and the objective is one plus twice the pair mass.
Restrict $\lambda$ to nonempty sets and divide by $L$, giving pair mass $L/2$; the verification uses \eqref{eq:block} with $f(\emp)$ omitted from $a$, integrates over the original anchor measure including $Q=\emp$, and divides by $L$.
Thus for all sufficiently large $n$, uniformly for $2\le k\le e^{cn}$ with $c=\min(\gamma,R)/2$, weak duality gives $e^{nr}=L\le\Delta_k$ and $1+L\le\Lambda_k\le\Lambda_k^*$.

\section{Triples and the matching upper bounds}\label{sec:triples}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:products} gives the three level-$k$ lower bounds, and Appendix~\ref{sec:deferred} transfers the product measure to ordered triples to prove $1+L\le\mathrm{BV}_d\le\mathrm{BV}_d^*$ at every finite degree $d$, so both degree infima are at least $1+L$.
We next reduce to polynomials and bound all five values from above by $\mathcal D_n(s)$.

\paragraph{Reduction to polynomials.}
Polynomials suffice at each fixed $n$.
For large integers $\ell$ the polynomial
$((1+t)/2)^\ell-2((1+s)/2)^\ell$ has positive mean by integrating the power over a fixed interval strictly above $s$.
Its positive-degree coefficients are nonnegative by the Schur product theorem and the harmonic decomposition.
Normalize the mean to one. Mixing arbitrarily little of this strictly feasible polynomial into a feasible series allows truncation with the sign condition intact, since $|P_j|\le1$ gives uniform convergence.
Letting the mixing weight tend to zero gives the same infimum $\mathcal D_n(s)$ over polynomials.

\paragraph{Upper bounds.}
Take any feasible Delsarte polynomial $g$ of degree $d$.
Its nonconstant coefficients with all matrix variables zero give a feasible point of $\mathrm{BV}_d^*$ with cost $g(1)$, since $g-1\le-1$ on $[-1,s]$.
For $\Lambda_k^*$ use $g(x\cdot y)-1$ at the empty anchor and zero elsewhere.
The empty anchor is isolated, and the addition formula gives positive semidefiniteness on all of $X$ for this continuous kernel.
The union sums are $g(1)-1$ on singletons, at most $-2$ on independent pairs and zero on larger sets, giving cost $g(1)$.
Let $m$ be the singleton mass of a feasible measure for $\Delta_k$.
If $m=0$, then $m\le g(1)$ since $g(1)\ge1$.
For $m>0$, take just the empty anchor, $f(\emp)=-m$ and $f(x)=1$.
The rank-one test is continuous on the full domain since the empty slot is isolated. It gives $m^2\le m+2\lambda(I_{=2})$.
Restricting to nonempty sets and dividing by $m$ gives feasibility for $\Lambda_k$, since any test extends by zero on empty slots.
Thus $m\le g(1)$ as well.

\paragraph{Conclusion.}
Taking infima over $g$ and using weak duality gives
$e^{nr}\le U_n\le\mathcal D_n(s)$ for every value in Theorem~\ref{thm:main} in the stated range.
If $\log k=o(n)$, then $k\le e^{cn}$ eventually for each fixed $0<r<F_S(s)$.
Taking logarithms and dividing by $n$ gives a lower limit at least $r$ and, by Salmon's rate theorem, an upper limit at most $F_S(s)$.
Letting $r$ increase to $F_S(s)$ proves the limits.
\end{proof}

\section{Verification and reproducibility}\label{sec:check}
The \href{https://github.com/6/clank-lab/tree/kissing-sdp-rate-v1/results/kissing-sdp-rate}{accompanying files} explain how to replay the Lean proofs.
In \texttt{KissingSDP}, \texttt{main\_theorem} proves Theorem~\ref{thm:main}, and Lemmas~\ref{lem:tail}--\ref{lem:restriction} correspond to \texttt{signed\_concentration}, \texttt{pair\_density\_existence} and \texttt{slot\_restriction}; Appendix~\ref{sec:appendix} lists six auxiliary lemmas.
The external inputs are Salmon's rate theorem, continuity and \eqref{eq:salmon} from arXiv:2610.21263v1; the spherical inner product law, Gegenbauer bounds, orthogonality, kernel positivity, addition formula \cite[(2.1)]{S} and Parseval's identity for the harmonic decomposition \cite[\S2]{S}; and the Gram factorization of the three-point blocks \cite[Theorem~3.1]{BV}.
Section~\ref{sec:input} proves $F_S(s)>0$ by cap covering, whereas Lean deduces injectivity of the continuous nonnegative rate from Salmon's slope identity (an interior zero would contradict the intermediate value theorem).

Lean uses finite Borel measures on ordered tuples and kernels invariant under anchor permutations.
We identify these programs with the unordered Radon formulations by hand in Appendix~\ref{sec:continuous}.
The kissing-number interpretation at $s=1/2$, the topological packing-graph property and Salmon's decimal for $F_S(1/2)$ also lie outside Lean.

\begin{appendices}
\section{Statements checked in Lean}\label{sec:appendix}
The following six lemmas are in \texttt{ProductWitness}.

The lemmas \texttt{support\_estimate} and \texttt{finite\_separation} check the scalar implication in \eqref{eq:sup} and the finite cube argument.
The lemma \texttt{spectral} bounds a bilinear form from a given operator norm.
The lemmas \texttt{product\_control} and \texttt{smallness} give a finite version of $L\rho C^q\le1$ when $h\le1/2$, $Lh\le1/4$ and $q(\varepsilon+h)\le1/4$.
Finally \texttt{anchored} proves nonnegativity in \eqref{eq:block} given the pair estimate and integrability.

All scalar variables are real except for the nonnegative integer $q$.
In the first lemma $H=hA$ and $T_0$ denotes the signed tail in \eqref{eq:sup}.

\begin{auxlemma}\label{lem:support}
Suppose $G\ge0$, $T_0\le D$, $0\le\varepsilon\le1$, $H\ge0$ and
\[
         H\le G+D\ \Longrightarrow\ 2D\le\varepsilon(G+D).
\]
Then $-H\le\varepsilon G-T_0$.
\end{auxlemma}

\begin{auxlemma}\label{lem:finite}
Let $I$ be a finite index set, $S\subseteq\R^I$ compact and convex and $h\ge0$.
If for every $a\in\R^I$ there exists $x\in S$ with
$-h\sum_{i\in I}|a_i|\le\sum_{i\in I}a_i x_i$, then some $x\in S$ has $|x_i|\le h$ for all $i$.
\end{auxlemma}

\begin{auxlemma}\label{lem:spectral}
Let $T,J$ be bounded linear operators on a real inner product space.
If $\|T-J\|\le\rho$, then for all $x,y$ in that space,
$|\langle x,Ty\rangle-\langle x,Jy\rangle|\le\rho\|x\|\|y\|$.
\end{auxlemma}

\begin{auxlemma}\label{lem:power}
If $C,t\ge0$, $C\le1+t$ and $qt\le1/2$, then $C^q(1-qt)\le1$.
\end{auxlemma}

\begin{auxlemma}\label{lem:smallness}
Suppose $C,L,\rho,\varepsilon,h\ge0$, $h\le1/2$, $C(1-h)\le1+\varepsilon$, $\rho(1-h)\le h$,
$Lh\le1/4$ and $q(\varepsilon+h)\le1/4$. Then $L\rho C^q\le1$.
\end{auxlemma}

\begin{auxlemma}\label{lem:anchored}
On a measure space with measure $\mu$, take real functions $w,f$ with $0\le w\le K$ everywhere.
Assume $L,\rho\ge0$, $L\rho K\le1$ and that $wf^2$ and $(wf)^2$ are integrable.
If the pair term $P$ satisfies
\[
 P\ \ge\ \left(\int wf\dd\mu\right)^2-\rho\int(wf)^2\dd\mu ,
\]
then for every $a$,
\[
 a^2+2aL\int wf\dd\mu+L\int wf^2\dd\mu+L^2P\ge0 .
\]
\end{auxlemma}
The last statement uses Lean's convention that the integral of a nonintegrable function is zero.
In \eqref{eq:block} every function integrated is bounded on a probability space.

\section{Continuous kernels and integration over anchors}\label{sec:continuous}
We use the finite-net argument from the union test in \cite[\S2]{H}.
For fixed $Q$ the four terms before completing the square define integration of $W(Q,\cdot,\cdot)$ against a finite positive measure on $I_1^2$.
Each term sums or integrates over the slots just enumerated, with nonnegative weights and total mass obtained by taking $f=1$.
For the auxiliary tests this measure is supported on pairs of compatible slots, since $w(x)$ vanishes at incompatible points.
Use the compact space of compatible slots and extend functions by zero elsewhere when integrating. The joint domain is closed, so these extensions of continuous kernels are Borel.
To approximate $W$ at this $Q$, give formal vectors $v_U$ the inner products
$\langle v_U,v_V\rangle=W(Q,U,V)$, quotient by null vectors and complete.
The squared distance between two vectors is the sum of the two diagonal entries minus twice the cross entry.
Thus $U\mapsto v_U$ is continuous and its image compact.
Project orthogonally onto the span of a finite $\delta$-net of this image.
Each residual has norm at most $\delta$, so the projected inner products differ from $W$ by at most $\delta^2$.
They are finite sums of continuous rank-one kernels by expansion in an orthonormal basis. Positivity passes to the uniform limit.

The original integral over slots is Borel in $Q$.
In ordered coordinates it uses finite sums of evaluations of $W$ and integrals of bounded Borel functions formed from $W$ and $B$ against $\mu$ or $\mu^2$.
To order the points measurably, write each strict coordinate inequality as a countable union of closed inequalities.
Lexicographically sorted tuples in each compact stratum therefore form a countable union of compact sets.
On each compact set the quotient map is injective with continuous inverse onto its image. These inverses agree on overlaps since the ordering is unique, giving a Borel ordering.
Thus Fubini gives \eqref{eq:test} without choosing the projections measurably in $Q$.

\paragraph{From ordered tuples to sets.}
On each stratum the map forgetting order is a continuous surjection between compact metric spaces.
Its product with the identity on the slot square is again a quotient map.
Thus continuous kernels invariant under anchor permutations descend to continuous kernels on sets, and conversely by composition. Symmetry and positive semidefiniteness are unchanged.
Reordering a tuple merely permutes the terms in the union sum, since the tuples have distinct entries and the anchor order is immaterial.
Push measures forward by forgetting order, or lift them using the Borel ordering above.
Both operations preserve stratum masses and integrals of union sums.
Finite Borel measures here are Radon by compact metrizability.
This identifies both primal objectives and all pointwise dual constraints with those of Appendix~\ref{sec:programs}.

\section{The five programs}\label{sec:programs}
\paragraph{The three level-$k$ values.}
Use finite nonnegative Radon measures and the sets $I_m$ of Section~\ref{sec:products}.
In each primal the union test \eqref{eq:test} runs over all continuous kernels symmetric and positive semidefinite in the two slots for every anchor.
\begin{itemize}
\item $\Delta_k$ \cite[\S3]{BO} maximizes singleton mass on $I_k$ with empty mass one. Both slots range over $I_1$.
\item $\Lambda_k$ \cite[(3)]{dL} maximizes one plus twice the pair mass on $I_k\setminus\{\emp\}$ with singleton mass one. Both slots are singletons.
\item $\Lambda_k^*$ \cite[(4)]{dL} minimizes $1+z$ over real $z$ and one such kernel with singleton slots. The sum in \eqref{eq:test} before integration must be at most $z$ on singletons, $-2$ on pairs and zero on larger sets.
\end{itemize}

\paragraph{The two degree-$d$ values.}
In $\mathrm{BV}_d$ \cite[\S4]{BV} the variable $x'$ is a nonnegative measure of finite support on two domains of sorted inner products: $\Omega_0=\{(t,t,1):-1\le t\le s\}$ (triples with exactly two points equal) and $\Omega$, the sorted triples in $[-1,s]^3$ giving a positive semidefinite Gram matrix with diagonal one.
Each mass counts all permutations together.
Write $p=x'(\Omega_0)/3$ and $Z=x'(\Omega)$.
The primal $\mathrm{BV}_d$ maximizes $1+p$ subject to positive semidefiniteness of the two-by-two matrix with rows $(1,p)$ and $(p,p+Z)$, together with
\[
 3+\int_{\Omega_0}P_j(t)\dd x'\ge0\quad(1\le j\le d),\qquad
 S_i(1,1,1)+\int_{\Omega_0\cup\Omega}S_i\dd x'\succeq0\quad(0\le i\le d).
\]
Here $S_i$ averages the polynomial matrix $Y_i$ of \cite[Theorems~3.1--3.2]{BV} over the six permutations of the inner products.
For $\mathrm{BV}_d^*$ \cite[Theorem~4.2]{BV}, choose $a_j\ge0$ for $1\le j\le d$, a positive semidefinite two-by-two matrix $(m_{ij})$ and positive semidefinite matrices $F_i$ of the sizes of $S_i$.
Put $\Phi=\sum_{i=0}^d\langle F_i,S_i\rangle$ using the trace inner product.
Minimize $1+\sum_j a_j+m_{11}+\Phi(1,1,1)$ subject to
\begin{align*}
 \sum_j a_jP_j(t)+2m_{12}+m_{22}+3\Phi(t,t,1)&\le-1 &&(-1\le t\le s),\\
 m_{22}+\Phi(v)&\le0 &&(v\in\Omega).
\end{align*}
Here $S_i(1,1,1)=0$ for $i>0$ as in \cite[\S4]{BV}.
All five optimizations use suprema or infima without assuming attainment.

\section{Proof of Lemma~\ref{lem:restriction} and three-point lower bounds}\label{sec:deferred}
\begin{proof}[Proof of Lemma~\ref{lem:restriction}]
Restrict a published kernel to compatible slots. Joint continuity and positive semidefiniteness pass to the restriction.
In every summand of \eqref{eq:test}, $Q\cup U$ and $Q\cup V$ are subsets of the independent set $S$, so the sum is unchanged.
This proves both primal assertions and preserves every pointwise dual inequality with the same scalar.
\end{proof}

\paragraph{Transfer to triples.}
Give ordered triples $(x,y,z)$ the following symmetric measure. Use $\mu$ on the diagonal, and on each of the three patterns with exactly two points equal use $LB\dd\mu^2$ on the two different points.
On distinct triples use
\[
             L^2B(x,y)B(x,z)B(y,z)\dd\mu^3 .
\]
Away from the diagonal, push this measure forward by sorting the three inner products.
The resulting $x'$ has $p=L$ and $Z$ equal to the total mass on distinct triples. We will impose finite support last.
The objective is $1+L$ and, since $L\rho\le1$, the pair constraints
$3(1+L\int bP_j\dd\nu)\ge0$ hold for $1\le j\le d$ by Lemma~\ref{lem:density}.

Factor out $\mu(dx)$ from the ordered measure.
The remaining kernel measure in $(y,z)$ integrates $f(y)f(z)$ to \eqref{eq:block} with $Q=\{x\}$ and $a=f(x)$.
The mass of its distinct part is $Z$ for each $x$ by rotation invariance.
Taking $f(x)=\xi$ and $f=\zeta$ elsewhere gives
$\xi^2+2L\xi\zeta+(L+Z)\zeta^2\ge0$, exactly the two-by-two constraint.
With pole $x$, each $Y_i$ has the form $E_i(y)E_i(z)^{\mathsf T}$, where $E_i$ is the matrix of basis evaluations in \cite[Theorem~3.1]{BV}.
For every vector $v$, apply \eqref{eq:block} to each coordinate of $E_i(y)^{\mathsf T}v$ and sum.
This proves positivity of the integrated block.
Permutations of the vertices induce all permutations of the inner products and preserve the measure.
Hence replacing $Y_i$ by $S_i$ leaves the integral unchanged, including the diagonal contribution at $(1,1,1)$.
Finally, on each compact domain $\Omega_0,\Omega$ separately, preserve the mass and all finitely many scalar and matrix entries by a finite atomic measure. For positive mass apply Carath\'eodory's theorem to the normalized integral of these continuous functions.
This meets the finite support requirement at each $d$ with the same objective.

Consequently $1+L\le\mathrm{BV}_d\le\mathrm{BV}_d^*$ by weak duality, so both degree infima are at least $1+L$.
\end{appendices}
\end{document}